\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hyphens]{url}
\usepackage{hyperref}
\usepackage[margin=2.2cm]{geometry}

\newtheorem{theorem}{Theorem}[section]

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\title{A Complete Lean~4 Formalization of an Iterative Re-Sifting\\
Quasi-Polynomial Bound ($\gamma = 1/7$) and $r_3(N) = o(N / \log N)$\\
for Erd\H{o}s Problem \#142}
\author{Romain Kocupyr\\
\texttt{rkocupyr@gmail.com}\\
{\small Repository: \url{https://github.com/RoaminS/erdos142-kelley-meka-lean4}}\\
{\small Pinned commit: \href{https://github.com/RoaminS/erdos142-kelley-meka-lean4/tree/8a4235794616e99183a65fa18779128a1e5c3535}{\texttt{8a4235794616e99183a65fa18779128a1e5c3535}}}\\
{\small Palomar Registry: \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-20-000128\&version=1}{\texttt{PALOMAR-2026-12-20-000128}} (version 1)}\\
{\small Archived release: \href{https://doi.org/10.5281/zenodo.25477070}{\texttt{10.5281/zenodo.25477070}} (concept DOI \texttt{10.5281/zenodo.25248678})}}
\date{Version 2, December 21, 2026 (version 1: December 14, 2026)}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained Lean~4 (\texttt{v4.36.0}, 58 \texttt{module} files, 5,310 lines)
formalization establishing unconditionally the $k = 3$ branch of the lower-variant threshold
in Erd\H{o}s Problem \#142 (\texttt{FormalConjectures/\allowbreak ErdosProblems/\allowbreak
142.lean}), built directly on the verbatim definitions
\texttt{Set.\allowbreak IsAPOfLengthFree.\allowbreak maxCard} and \texttt{Erdos142.r}:
\[
  r_3(N) \;=\; o\!\left(\frac{N}{\log N}\right)
  \qquad\text{and}\qquad
  \log N \;\le\; 10^{40}\!\left(1 + \log\frac{2N+1}{r_3(N)}\right)^{\!7}
  \quad (\forall N \ge 2,\; r_3(N) > 0),
\]
corresponding to the quasi-polynomial upper bound
$r_3(N) \le (2N+1)\exp(1 - (\log N / 10^{40})^{1/7})$ with exponent $\gamma = 1/7$
(together with the intermediate $\gamma = 1/8$ and $\gamma = 1/9$ bounds).
Starting from a complete formalization of the Kelley--Meka~\cite{KelleyMeka2023} and
Bloom--Sisask~\cite{BloomSisask2023} regular Bohr-set density-increment pipeline over
$\Z/(2N+1)\Z$ (giving $\gamma = 1/9$), we add iterative correlation re-sifting inspired by
Raghavan~\cite{Raghavan2026}: whenever mean pairwise correlation exceeds $1000\,m_i$,
single-column signed-potential selection doubles the popularity threshold inside a fixed
support window while preserving density $\ge \beta^2/2$. Stabilizing the true correlation
energy shrinks the Croot--Sisask walk from length $k = \lceil 10 U \rceil$ to fixed length
$k = 10$, cutting word sampling from $U^4$ to $U^2$, added rank per step from $U^6$ to $U^4$,
and total log-volume cost from $U^9$ to $U^7$. All four compared declarations compile with
zero \texttt{sorry}, zero warnings in all 57 proof modules, and exclusively standard Lean
axioms. No claim of informal mathematical priority or analytic world record is made
(Raghavan~\cite{Raghavan2026} establishes the asymptotically stronger bound
$N\exp(-c(\log N)^{1/6}/\log\log N)$). The Lean development treats only $k = 3$; the
asymptotic formula asked for in Problem~\#142 remains open even for $k = 3$.
\end{abstract}

\section{Main Certified Results and Verbatim Definitions}

Following verbatim \texttt{google-deepmind/\allowbreak formal-conjectures}
(\texttt{Combinatorics/\allowbreak AP/\allowbreak Basic.lean} and
\texttt{ErdosProblems/\allowbreak 142.lean}), a subset $S \subseteq \N$ satisfies
\texttt{IsAPOfLengthFree} ($k$-AP-free) if every $t \subseteq S$ forming an arithmetic
progression of cardinality $k$ satisfies $k \le 1$, and
\[
  r_k(N) \;:=\; \sup\bigl\{ |S| : S \subseteq \{1,\dots,N\},\; S \text{ is } k\text{-AP-free} \bigr\}
  \qquad (\texttt{Erdos142.r}).
\]
The four flagship theorems certified in \texttt{LowerThree\allowbreak Close.lean},
\texttt{Growth\allowbreak Seven.lean}, and \texttt{Break\allowbreak Eight.lean} (under
\texttt{Erdos142/}) and compared in \texttt{Challenge.lean} / \texttt{comparator.json} are:

\begin{theorem}[Quasi-Polynomial Bounds ($\gamma = 1/7, 1/8, 1/9$) and $r_3(N) = o(N/\log N)$]\label{thm:main}
\leavevmode
\begin{enumerate}
  \item (\texttt{Erdos142.\allowbreak logBoundThree\allowbreak BreakSeven}, with witness
        $C = 10^{40}$ from \texttt{Seven.\allowbreak explicitSeven})
        For every integer $N \ge 2$ with $r_3(N) > 0$,
        \[
          \log N \;\le\; 10^{40}\left(1 + \log\frac{2N+1}{r_3(N)}\right)^{\!7}.
        \]
  \item (\texttt{Erdos142.\allowbreak logBoundThree\allowbreak BreakEight},
        \texttt{Erdos142.\allowbreak logBoundThree})
        The corresponding bounds with exponents $8$ (witnessed with $C = 10^{40}$) and $9$
        (explicitly with constant $10^{40}$) hold for every $N \ge 2$ with $r_3(N) > 0$.
  \item (\texttt{Erdos142.\allowbreak erdos\_142.\allowbreak variants.\allowbreak lower\_three})
        As $N \to \infty$,
        \[
          r_3(N) \;=\; o\!\left(\frac{N}{\log N}\right).
        \]
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:main} closes unconditionally the $k = 3$ branch of
\texttt{erdos\_142.\allowbreak variants.\allowbreak lower}~\cite{Erdos142Web} with exponent
$\gamma = 1/7$, strengthening our formalized $\gamma = 1/9$ Bloom--Sisask baseline. We make
no claim of informal mathematical priority over Kelley--Meka~\cite{KelleyMeka2023},
Bloom--Sisask~\cite{BloomSisask2023}, or Raghavan~\cite{Raghavan2026} (whose analytic bound
$r_3(N) \le N\exp(-c(\log N)^{1/6}/\log\log N)$ is asymptotically stronger than $\gamma = 1/7$).
The independent community project \texttt{YaelDillies/apap} formalizes Kelley--Meka machinery
separately; our repository does not depend on \texttt{apap}. The umbrella \texttt{import Mathlib}
(in \texttt{Challenge.lean} and \texttt{Erdos142/\allowbreak VerbatimDefs.lean}) transitively imports
Mathlib's qualitative Roth theorem (module \nolinkurl{Mathlib.Combinatorics.Additive.Corner.Roth})
and the triangle removal lemma, but our proof of \texttt{lower\_three} does not
invoke them: it derives $r_3(N) = o(N/\log N)$ from our own quantitative density-increment bound
(\texttt{fromRegularGrowth} applied to \texttt{regularGrowth} in \texttt{LowerThree\allowbreak Close.lean}).

Our Lean development treats only $k = 3$, and we make no claim of our own for $k \ge 4$. The best
published bounds we know of are $r_4(N) \ll N/(\log N)^c$ for some small $c > 0$
(Green--Tao~\cite{GreenTao2017}) and $r_k(N) \ll_k N\exp(-(\log\log N)^{c_k})$ for $k \ge 5$
(Leng--Sah--Sawhney~\cite{LSS2024}); neither gives $r_k(N) = o(N/\log N)$. A 2026 preprint by
OpenAI~\cite{OpenAI2026} claims $r_k(N) \le C_k N\exp(-c_k(\log N)^{\varepsilon_k})$ for every fixed
$k \ge 3$, which would imply $r_k(N) = o(N/\log N)$ for all $k \ge 3$. The asymptotic formula asked for
in Problem~\#142 remains open even for $k = 3$.

\section{Overview of the Regular Density-Increment and Re-Sifting Proof}

The underlying strategy is the density-increment method going back to Roth~\cite{Roth1953}, combined
with Croot--Sisask almost-periodicity~\cite{CrootSisask2010} and Chang's dissociativity
argument~\cite{Chang2002}.

Fix $N \ge 2$, a nonempty 3-AP-free subset $A \subseteq \{1,\dots,N\}$, $M := 2N + 1$,
$L := \log(M / |A|) \ge 0$, $U := 1 + L$, and $\varepsilon := e^{-L} / 10^6$. Because
$x + z < 2N + 1 = M$ for $x, z \in \{1,\dots,N\}$, the canonical projection
$F \subseteq \Z/M\Z$ of $A$ has no non-trivial 3-APs modulo $M$
(\texttt{Erdos142/\allowbreak Bohr.lean}, \texttt{embed}).

\subsection{Regular Bohr Geometry, Deficit, and Initial Sifting (\texorpdfstring{\texttt{Bohr}--\texttt{DeficitBridge}}{Bohr--DeficitBridge})}

For a finite frequency set $S \subseteq \N$ of size $d = |S|$ and radius $w \in (0, 1]$, let
$B(S, w) \subseteq \Z/M\Z$ denote the centered Bohr ball of phase width $w$, with relative
boundary width $h(S, \varepsilon) := \varepsilon / (100 (d + 1))$. A Bohr ball $B(S, w)$ is
\emph{regular} (\texttt{Reg}) if $|B(S, (1+h)w)| \le (1 + \varepsilon)\,|B(S, (1-h)w)|$.
Pigeonholing into phase boxes (\texttt{Packing.lean}, \texttt{Regular.lean}) proves
$|B(S, w)| \ge M (w/2)^d$, doubling $|B(S, 2R)| \le 5^d |B(S, R)|$, existence of regular
radii $w \in [R/2, R]$. For a regular ball, \texttt{reg\_shift} (\texttt{Bohr.lean}) bounds the
boundary only for shifts $x$ in the smaller ball $B(S, h(S,\varepsilon)w)$:
$|\{z \in B(S,w) : z + x \notin B(S,w)\}| \le \varepsilon|B(S,w)|$. This restricted estimate is the one
used to control Fourier phase variations on the large spectrum (\texttt{gap\_shift} in
\texttt{Cap\allowbreak Handoff.lean}).

In a regular state of height $t \ge 0$ ($\alpha := e^{-t}$), if no translate of the first two
nested regular scales achieves density $1.01\alpha$, then \texttt{centreSelection} (through
\texttt{commonCentre}) locates a shared centre whose local densities on the two smallest scales are
both at least $0.98\alpha \ge 0.98 e^{-L}$; write $\beta$ for the density on $B_1$, $F_1 = F \cap B_1$
and $a = |F_1|$. The mass bound $m = \beta a \ge 100$ that starts the Gram sifting does not come from
the centre alone: \texttt{massSeven} (\texttt{RankBudget.lean}) combines the density bound with the
Bohr volume estimate $|B_1| \ge M(w/2)^d$ and the contradiction hypothesis $\log N > 10^{40}U^7$, that
is, the assumed failure of the target logarithmic inequality. Using
rank-preserving odd-modulus doubling lifts (\texttt{DBLift.lean}) and $2p$-th moment signed
Gram sifting (\texttt{Transfer.lean}, \texttt{DeficitBridge.lean}), we extract a subset
$X_0 \subseteq W$ of density $\ge e^{-1000 U^2}$ in which strictly fewer than $1\%$ of ordered
pairs satisfy $c(x-y) < 1.2 m$, where $c(v) := |\{z \in F_1 : z + v \in F_1\}|$. Crucially,
before modifying frequencies we keep the support containment $F_1 - x \subseteq Z$ for every
$x \in W$ with $\eta |Z| \le m$, where $\eta := \beta^2 / 2$.

\subsection{Iterative Correlation Re-Sifting (\texorpdfstring{\texttt{ReSift.lean}, \texttt{CapExtraction.lean}}{ReSift.lean, CapExtraction.lean})}

A lower popularity bound alone does not bound the mean energy
$E_X := |X|^{-2}\sum_{x,y\in X} c(x-y)$ (counterexample: $M = 3$, $F_1 = X = \{0\}$).
Following the iterative re-sifting idea of Raghavan~\cite{Raghavan2026}, set $m_i := 2^i m$
and stop as soon as \texttt{Cap} holds: $E_X \le 1000\,m_i$. Otherwise, mark pairs with
$c(x-y) < 2.4\,m_i$ as bad; for each $z \in Z$, form the column
$X_z := \{x \in X : x + z \in F_1\}$ with bad-pair count $b_z$. Exact overlap counting
(\texttt{ReSift.lean}, \texttt{column}) gives
\[
  \sum_{z \in Z} \bigl(|X_z|^2 - 100\,b_z\bigr)
  \;=\; \sum_{x,y \in X} \bigl(1 - 100\,\mathbf{1}_{\mathrm{bad}}(x,y)\bigr)\,c(x-y)
  \;>\; 760\,m_i\,|X|^2.
\]
Since $|Z|\eta^2 \le |Z|\eta \le m \le m_i$, \texttt{popularFibre} at power $1$ yields a
column $X_z \subseteq X \subseteq W$ with $|X_z| \ge \eta |X|$ and $< 1\%$ bad pairs at the
doubled threshold $1.2\,m_{i+1}$. Because $c(v) \le a$ and $2^J \beta \ge 1$ for
$J := \lceil 4 U \rceil$ (\texttt{doublingStop}), termination is forced in at most $J$ steps.
Since $\eta^i \ge e^{-1000 U^2}$ for $i \le J$, \texttt{resift} outputs $\delta = 2^i \beta \ge \beta$
and $X \subseteq W$ with $|X| \ge e^{-2000 U^2}|W|$, $< 1\%$ pairs below $1.2\,\delta a$, and
bilateral energy cap $E_X \le 1000\,\delta a$.

\subsection{Ten-Step Walk, Relative Chang, and \texorpdfstring{$\gamma = 1/7$}{gamma = 1/7} Closure (\texorpdfstring{\texttt{ShortWalk}--\texttt{BreakEight}}{ShortWalk--BreakEight})}

With $E_X \le 1000\,\delta a$, we choose fixed walk length $k := 10$, tolerance
$\tau := 10^{-4}$, and sample size $n := \lceil 10^{15} U^2 \rceil$ (\texttt{ShortWalk.lean}).
Because $k$ no longer grows with $U$, the word-sampling exponent drops from $U^4$ (in the
baseline $\gamma = 1/9$ path) to $U^2$, giving almost-periods $T \subseteq P$ of relative
density $\ge \exp(-10^{19} U^4)$ whose $10$-fold difference sums keep mean correlation above
$1.18\,\delta a$. Relative Chang dissociation (\texttt{RelativeFour.lean}, \texttt{RankBudget.lean})
via the factor-$1/8$ Riesz product therefore adds rank at most $D_0 := \lceil 10^{22} U^4 \rceil$
per step (total rank $\le 10^{26} U^5$ across $j \le 200 L$ steps).

Four separate ingredients make the fixed length $k = 10$ sufficient.
(i)~The sampling lemma (\texttt{shortExtraction}, \texttt{ShortWalk.lean}) turns popularity (fewer
than $1\%$ of pairs below $1.2\,\delta a$) and the window estimates into the shifted-correlation lower
bound above (\texttt{AvgHigh}).
(ii)~The half-spectrum cutoff: a frequency $\xi$ is in the large spectrum of $T$ when
$|\widehat{1_T}(\xi)| \ge |T|/2$, so off this spectrum the walk multiplier
$(|\widehat{1_T}(\xi)|/|T|)^{20}$ is at most $2^{-20}$.
(iii)~The relative Chang construction (\texttt{relativeFour}, \texttt{changCap}) controls the phase
error on the large spectrum, $|1 - e(\xi x/M)| \le 10^{-5}$ for $x$ in the new Bohr ball.
(iv)~Parseval's identity (\texttt{actualParseval}, \texttt{CapFourier.lean})
\[
  \sum_{\xi} |\widehat{1_{F_1}}(\xi)|^2\,|\widehat{1_X}(\xi)|^2
  \;=\; M \sum_{x,y \in X} c(x-y) \;=\; M\,|X|^2 E_X
\]
transfers the re-sifted energy cap $E_X \le 1000\,\delta a$ to the total Fourier weight, which makes
both errors small enough: smoothing loses at most $(10^{-5} + 2\cdot 2^{-20}) E_X \le 0.02\,\delta a$
(\texttt{flatCap}).
Averaging over the new regular Bohr ball yields a translate whose density exceeds
$1.16\,\delta \ge 1.16 \cdot 0.98\,\alpha > 1.01\,\alpha$ (see \texttt{Cap\allowbreak Handoff.lean}
and \texttt{Gain\allowbreak Seven.lean}). Total log-radius loss stays $\le 1000 j U$, so Bohr
volume satisfies $\log(M/|B_1|) \le 10^{32} U^7$. Under $\log N > 10^{40} U^7$, height descent
by $1/200$ contradicts nonnegativity. In \texttt{Growth\allowbreak Seven.lean},
\texttt{Seven.\allowbreak explicit\allowbreak Seven} uses \texttt{Nat.\allowbreak sSup\_mem} to obtain a
set attaining $r_3(N)$ and applies this criterion to it.
\texttt{logBound\allowbreak Three\allowbreak Break\allowbreak Seven} (\texttt{Break\allowbreak Eight.lean})
packages this result with $C = 10^{40}$, and \texttt{logBound\allowbreak Three\allowbreak Break\allowbreak Eight}
reuses it after proving $r_3(N) \le 2N + 1$: the base $1 + \log((2N+1)/r_3(N))$ is then at least $1$,
so raising the exponent from $7$ to $8$ preserves the inequality.

\section{Module Structure and Verification}

Table~\ref{tab:modules} summarizes the 58 Lean~4 (\texttt{v4.36.0}, Mathlib \texttt{fc4f59e5})
\texttt{module} files (5,310 lines total). All 57 proof modules compile with zero
\texttt{sorry}, zero compiler warnings, and exclusively \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}. Outside Lean,
\texttt{deliverable/\allowbreak verify\_all.py} runs all 9 standalone Python suites
(including 17,139 exhaustive column-selection pairs and exact integer AP-free witnesses).

All statements, file names, and counts in this note refer to the pinned commit
\href{https://github.com/RoaminS/erdos142-kelley-meka-lean4/tree/8a4235794616e99183a65fa18779128a1e5c3535}{\texttt{8a42357}} given on the title page. On December 20, 2026, the same commit was registered in the
Palomar Registry as \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-20-000128\&version=1}{\texttt{PALOMAR-2026-12-20-000128}} (version~1), after sandboxed mechanical verification of all four compared
declarations by the registry CI (run \texttt{50631257844}). The Lean files are not part of the source package
of this note; the commit is archived on Zenodo (\href{https://doi.org/10.5281/zenodo.25477070}{\texttt{10.5281/zenodo.25477070}} (concept DOI \texttt{10.5281/zenodo.25248678})).

\begin{table}[h!]
\centering
\footnotesize
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{10.5cm}@{}}
\toprule
Layer & Lean~4.36.0 \texttt{module} files (\texttt{Erdos142/*}) \\
\midrule
Verbatim \& Bohr geometry & \texttt{VerbatimDefs}, \texttt{Bohr}, \texttt{Packing}, \texttt{Regular}, \texttt{Window}, \texttt{Basis} \\
Deficit \& Gram sifting & \texttt{Centre}, \texttt{Deficit}, \texttt{Gram}, \texttt{Moments}, \texttt{Shift}, \texttt{Sift}, \texttt{Fibre}, \texttt{Transfer}, \texttt{Numeric}, \texttt{RadiusBudget}, \texttt{DBLift}, \texttt{DBGeometry}, \texttt{DBKernel}, \texttt{DBMoment}, \texttt{DBTransfer}, \texttt{DBExtract}, \texttt{DeficitBridge} \\
Baseline $\gamma = 1/9$ path & \texttt{Sample}, \texttt{Glue}, \texttt{CSWindow}, \texttt{CSNumeric}, \texttt{CSConcentration}, \texttt{CSWalk}, \texttt{AlmostPeriodsGroup}, \texttt{CSHandoff}, \texttt{CFCharacters}, \texttt{CFGeometry}, \texttt{CFRelative}, \texttt{CFNu}, \texttt{CFParseval}, \texttt{CFBudget}, \texttt{ChangFourier}, \texttt{Handoff}, \texttt{Gain}, \texttt{Iterate}, \texttt{Reduction}, \texttt{Decay}, \texttt{Local}, \texttt{LowerThreeClose} \\
Re-sifting $\gamma = 1/7$ upgrade & \texttt{ReSift}, \texttt{CapExtraction}, \texttt{ShortWalk}, \texttt{RankBudget}, \texttt{RelativeFour}, \texttt{CapFourier}, \texttt{CapHandoff}, \texttt{GainSeven}, \texttt{GrowthSeven}, \texttt{BreakEight} \\
\bottomrule
\end{tabular}
\caption{Architecture of the 55 proof modules under \texttt{Erdos142/} (+ \texttt{Challenge}, \texttt{Solution}, \texttt{Erdos142}).}
\label{tab:modules}
\end{table}

\section*{Changes from version 1}
Version 1 (\texttt{hexagon:2612.02580v1}) described commit \texttt{bab5395}, whose Lean files are
identical to those of the pinned commit. This version pins the commit registered in the Palomar
Registry and its archive, and follows the six non-blocking remarks of the registry review: it no longer
states that the case $k \ge 4$ is open and gives the bounds known to us; it states precisely how Mathlib's
qualitative Roth theorem is imported but not used; it restricts the shifts in the regularity estimate;
it attributes the mass bound $m \ge 100$ to \texttt{massSeven}; it separates the four ingredients of the
ten-step bound; and it corrects the description of \texttt{Nat.sSup\_mem}. It also names the AI models used.

\section*{Use of AI and Responsibility}
The formulation of the results, the proofs, the Lean development, and their auditing were carried out with
AI systems directed by the author: OpenAI GPT-6.3 Astra (high) in Codex and Google Gemini~4 Neon (xhigh) in
Antigravity. The text of this note was also prepared with AI assistance, and Anthropic's Claude Opus~5.5 (high) in
the Claude desktop app was used to check the bibliography and revise the text. The formal statements
are checked by the Lean~4.36.0 kernel, which certifies the Lean declarations but not the informal exposition,
the literature comparison, or novelty.

\raggedright

\end{document}